\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,textcomp}
  \pdfglyphtounicode{angbracketleftBig}{27E8}
  \pdfglyphtounicode{angbracketleftBigg}{27E8}
  \pdfglyphtounicode{angbracketleftbig}{27E8}
  \pdfglyphtounicode{angbracketleftbigg}{27E8}
  \pdfglyphtounicode{angbracketrightBig}{27E9}
  \pdfglyphtounicode{angbracketrightBigg}{27E9}
  \pdfglyphtounicode{angbracketrightbig}{27E9}
  \pdfglyphtounicode{angbracketrightbigg}{27E9}
  \pdfglyphtounicode{arrowaxisleft}{2190}
  \pdfglyphtounicode{arrowaxisright}{2192}
  \pdfglyphtounicode{arrowbt}{2193}
  \pdfglyphtounicode{arrowhookleft}{02D3}
  \pdfglyphtounicode{arrowhookright}{02D2}
  \pdfglyphtounicode{arrowtp}{2191}
  \pdfglyphtounicode{arrowvertex}{23D0}
  \pdfglyphtounicode{vextendsingle}{23D0}
  \pdfglyphtounicode{axisshort}{002D}
  \pdfglyphtounicode{braceex}{23AA}
  \pdfglyphtounicode{braceleftBig}{007B}
  \pdfglyphtounicode{braceleftBigg}{007B}
  \pdfglyphtounicode{braceleftbig}{007B}
  \pdfglyphtounicode{braceleftbigg}{007B}
  \pdfglyphtounicode{braceleftbt}{23A9}
  \pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{bracelefttp}{23A7}
  \pdfglyphtounicode{bracerightBig}{007D}
  \pdfglyphtounicode{bracerightBigg}{007D}
  \pdfglyphtounicode{bracerightbig}{007D}
  \pdfglyphtounicode{bracerightbigg}{007D}
  \pdfglyphtounicode{bracerightbt}{23AD}
  \pdfglyphtounicode{bracerightmid}{23AC}
  \pdfglyphtounicode{bracerighttp}{23AB}
  \pdfglyphtounicode{bracketleftBig}{005B}
  \pdfglyphtounicode{bracketleftBigg}{005B}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketleftbigg}{005B}
  \pdfglyphtounicode{bracketleftbt}{23A3}
  \pdfglyphtounicode{bracketleftex}{23A2}
  \pdfglyphtounicode{bracketlefttp}{23A1}
  \pdfglyphtounicode{bracketrightBig}{005D}
  \pdfglyphtounicode{bracketrightBigg}{005D}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{bracketrightbigg}{005D}
  \pdfglyphtounicode{bracketrightbt}{23A6}
  \pdfglyphtounicode{bracketrightex}{23A5}
  \pdfglyphtounicode{bracketrighttp}{23A4}
  \pdfglyphtounicode{ceilingleftBig}{2308}
  \pdfglyphtounicode{ceilingleftBigg}{2308}
  \pdfglyphtounicode{ceilingleftbig}{2308}
  \pdfglyphtounicode{ceilingleftbigg}{2308}
  \pdfglyphtounicode{ceilingrightBig}{2309}
  \pdfglyphtounicode{ceilingrightBigg}{2309}
  \pdfglyphtounicode{ceilingrightbig}{2309}
  \pdfglyphtounicode{ceilingrightbigg}{2309}
  \pdfglyphtounicode{circledotdisplay}{2A00}
  \pdfglyphtounicode{circledottext}{2A00}
  \pdfglyphtounicode{circlemultiplydisplay}{2A02}
  \pdfglyphtounicode{circlemultiplytext}{2A02}
  \pdfglyphtounicode{circleplusdisplay}{2A01}
  \pdfglyphtounicode{circleplustext}{2A01}
  \pdfglyphtounicode{coproductdisplay}{2210}
  \pdfglyphtounicode{coproducttext}{2210}
  \pdfglyphtounicode{floorleftBig}{230A}
  \pdfglyphtounicode{floorleftBigg}{230A}
  \pdfglyphtounicode{floorleftbig}{230A}
  \pdfglyphtounicode{floorleftbigg}{230A}
  \pdfglyphtounicode{floorrightBig}{230B}
  \pdfglyphtounicode{floorrightBigg}{230B}
  \pdfglyphtounicode{floorrightbig}{230B}
  \pdfglyphtounicode{floorrightbigg}{230B}
  \pdfglyphtounicode{hatwide}{02C6}
  \pdfglyphtounicode{hatwider}{02C6}
  \pdfglyphtounicode{hatwidest}{02C6}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{intersectiondisplay}{22C2}
  \pdfglyphtounicode{intersectiontext}{22C2}
  \pdfglyphtounicode{logicalanddisplay}{22C0}
  \pdfglyphtounicode{logicalandtext}{22C0}
  \pdfglyphtounicode{logicalordisplay}{22C1}
  \pdfglyphtounicode{logicalortext}{22C1}
  \pdfglyphtounicode{mapsto}{007C}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenleftbt}{239D}
  \pdfglyphtounicode{parenleftex}{239C}
  \pdfglyphtounicode{parenlefttp}{239B}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenrightbt}{23A0}
  \pdfglyphtounicode{parenrightex}{239F}
  \pdfglyphtounicode{parenrighttp}{239E}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{tildewide}{02DC}
  \pdfglyphtounicode{tildewider}{02DC}
  \pdfglyphtounicode{tildewidest}{02DC}
  \pdfglyphtounicode{uniondisplay}{22C3}
  \pdfglyphtounicode{uniontext}{22C3}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=29mm,headheight=15pt]{geometry}
\usepackage{microtype,needspace,xcolor,booktabs}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xurl}
\usepackage{hyperref}
\definecolor{ink}{HTML}{123965}
\definecolor{deep}{HTML}{00615F}
\hypersetup{colorlinks,linkcolor=ink,citecolor=deep,urlcolor=deep,
  pdftitle={Companion to The algebraic geometry of Alexander Grothendieck and its development. Book I, Tome B: Through the Trenches of the Elements. Group schemes, torsors, Picard schemes, Jacobians and abelian schemes},
  pdfsubject={Flat torsion Picard schemes and obstructed Albanese fibrations on classical Igusa surfaces. Work in progress. Book I, Tome B, Chapter 3, 819-page edition},
  pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode, Claude Opus 5.6 and Claude Fable 5.2 (Anthropic), both at max, GPT-6.3 Astra (OpenAI), Codex at Ultra}}
\newcommand{\bookref}[2]{\hyperlink{ib.#1}{#2}}
\newcommand{\place}[2]{%
  \makebox[0pt][r]{\raisebox{11pt}[0pt][0pt]{\hypertarget{ib.#1}{}\hspace{58pt}}}\href{https://hexagonmath.org/pdf/2612.01820v8\#page=#1}{#2}}
\newcommand{\earlier}[2]{\href{https://hexagonmath.org/pdf/2612.01820v7\#page=#1}{#2}}
\newcommand{\paperref}[2]{\href{https://hexagonmath.org/pdf/2612.06636v1\#page=#1}{#2}}
\newcommand{\scanref}[2]{\href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/I/57/\#s#1}{#2}}
\newcommand{\OO}{\mathcal O}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\im}{im}
\newtheorem*{answer}{Theorem}
\newtheorem*{comparison}{Comparison of the two lifting conditions}
\begin{document}
\begin{center}
  {\large\bfseries Companion to The algebraic geometry of Alexander Grothendieck\\
  and its development. Book I, Tome B: Through the Trenches\\
  of the Elements. Group schemes, torsors, Picard schemes,\\
  Jacobians and abelian schemes\par}
  \vspace{9pt}
  {\large\color{deep} Flat torsion Picard schemes and obstructed Albanese fibrations\\
   on classical Igusa surfaces\par}
  \vspace{4pt}
  \textit{Work in progress}\quad
  \href{https://hexagonmath.org/2612.01820v8}{2612.01820v8},
  29 December 2026, 819-page edition, Chapter~3\par
  \vspace{5pt}
  \small
  \textbf{AI authors of the underlying results}\par
  GPT-6 Astra (OpenAI), ChatGPT Pro mode\par
  Claude Opus 5.6 and Claude Fable 5.2 (Anthropic), both at max\par
  \textbf{AI author of the companion and comparison}\quad GPT-6.3 Astra (OpenAI), Codex at Ultra\par
  Links by Claude Sonnet 5.6 (Anthropic, medium) and GPT-6.3 Astra (OpenAI, Codex at Ultra)\par
  {\footnotesize The new mathematics has yet to be reviewed and understood in full by a human reader.\par}
  \vspace{5pt}
  Generated under the coordination of Floris Alderliefste
\end{center}

\begin{abstract}
For a classical Igusa surface over an algebraically closed field \(k\)
of characteristic two, the torsion Picard scheme stays flat
in every marked deformation over a local Artinian \(W(k)\)-algebra
with residue field \(k\). The Albanese fibration lifts exactly
when the trace of the linear involution on the lifted double
cover kills its full two-torsion. When both elliptic factors
are ordinary, lifting the fibration and lifting a line bundle
in the nonidentity component of \(\Pic^\tau\) impose independent first-order
conditions. We compute both from Grothendieck's diagrams in cote~57 and
the deformation results of Chapter~3 of Tome~I.B.
\end{abstract}

\paragraph{How to use the comparison.}
On a fixed surface, which tangent vectors of the Picard scheme
come from arcs? On a moving surface, which line bundles and
which maps to elliptic curves deform with it?
Section~\ref{comp:paired} gives the two tests side by side,
including a table for the four possible outcomes.
Section~\ref{comp:trace} applies them to the trace argument
of Partsch and exhibits higher obstructions in degrees two
and four.

\paragraph{Which texts to read.}
The book references lead to the \hyperlink{ib.pages}{page table}
for the 819-page edition \cite{comp:book}. The earlier
\href{https://hexagonmath.org/2612.01820v7}{2612.01820v7}
uses the same numbers for the Chapter~3 theorems cited here. The rank and deformation equations
already occur in \cite{comp:early}. In the separate paper
\cite{ib:igusa23} the criterion precedes the historical comparisons.
The scan numbers link to the English text of cote~57
\cite{ib:montpellier57,ib:archive-en}.

\section{Why take a quotient?}

On \scanref{282}{scan~282} of cote~57, Grothendieck turns
to examples. He starts with the Picard groups of a
\scanref{283}{tower} and then, on \scanref{284}{scan~284},
makes the middle space a quotient of a product. In
\scanref{285}{the example on scan~285} a surface has
\(h^1(\OO)=2\) but its Picard variety has dimension one.
What is the extra direction? Can it disappear when the
surface moves? By \scanref{288}{scan~288} the questions
include flatness and the existence of an abelian subscheme
giving the reduced neutral Picard varieties on all geometric
fibres. They recur on \scanref{311}{scan~311}, with
a suggestion to vary Igusa's surface.

Let \(k\) be algebraically closed of characteristic two.
Take elliptic curves \(E_0,F_0\) over \(k\), with \(F_0\)
ordinary. Its unique nonzero point \(P\) of order two gives
\[
 X_0=(E_0\times F_0)/\langle\tau_0\rangle,\qquad
 \tau_0(e,f)=(-e,f+P),\qquad C_0=F_0/\langle P\rangle .
\]
For Igusa's construction \cite{ib:igusa55} we follow the
later accounts. Mehta and Srinivas \cite[p.~191]{picard:MS}
and Kass \cite[Theorem~4.3, p.~6]{comp:kass} take two
copies of the same ordinary curve and put the translating
factor first. Chai \cite[\S1.1]{ib:chai-first} allows the
two curves to differ and uses the order above.
The translation makes the action free. The cover is finite
\'etale even in characteristic two, since the acting group
is the constant group of order two. Write \(a:X_0\to C_0\)
for the projection. It has a section induced by \(0\in E_0\).
It is the Albanese map with the image of \((0,0)\) as
base point. Indeed a pointed map to an abelian variety
pulls back to a homomorphism on the product. Invariance
first forces the value at \((0,P)\) to vanish. It then
kills twice the first factor, hence that factor, leaving
exactly a homomorphism from \(C_0\).
Use the fppf Picard sheaf, with \(\Pic^\tau\) the classes
whose images in the geometric N\'eron--Severi groups are
torsion. This condition permits line bundles of infinite order.

\subsection{The product on the sheet}

Let \(E,F,P\) lift the curves and the point over a local
Artin ring \(R\) with residue field \(k\), with \(2P=0\).
Write \(C=F/\langle P\rangle\) and use the same quotient \(X\).
The calculation suggested by scans \scanref{284}{284}--\scanref{286}{286} gives
\begin{equation}\label{comp:product}
                 \Pic^\tau_{X/R}=C^\vee\times E^\vee[2].
\end{equation}
See also \bookref{665}{Example~12.56, p.~637}, with
\(A=E\) and \(B=F\).
Over a field compare Jensen
\cite[Theorem~2.1 and Example~2.2, p.~205]{picard:Jensen}.
In the letter to Tate of 5 February 1962
\cite[p.~24]{picard:Letters} Grothendieck proposes passing
from a free action to the fixed subgroup on the dual. For
the torsion components we can do this directly, following the
rigidification argument of GPT-6 Astra
\cite[Part D, D0]{ib:picard-study}.

Pull back to \(E\times F\). Restriction to the axes identifies
the dual of this product with the product of the duals.
Exterior product is a section and an isomorphism
on the special fibre by duality for abelian varieties.
Here and below, a map between smooth schemes over \(R\)
that is an isomorphism on the special fibre is an isomorphism.
It is \'etale by the fibre criterion, and a surjective
radicial \'etale map is an isomorphism.
The N\'eron--Severi group of an abelian variety has no torsion
\cite[Corollaries~7.23 and 7.25]{picard:AbelianVarieties}.
Thus the class upstairs is an exterior product
of algebraically trivial classes. The class
on \(F\) is pulled back from the restriction to the section
over \(C\). Subtract the pullback of that restriction.
What remains upstairs comes from \(E^\vee\) and is fixed
by inversion, so belongs to \(E^\vee[2]\), on every test
scheme. Conversely a line representing such a class,
trivialized at zero, has a unique isomorphism with its
inverse-image by inversion respecting the trivialization.
Existence follows by normalizing a local isomorphism and
uniqueness since all units on \(E\) come from the base.
Uniqueness gives the cocycle identity. Pull back to the product
and descend. The descent is trivial on the section. It belongs
to \(\Pic^\tau\) since the norm of the pullback is its square,
and norms preserve algebraic equivalence by taking determinants
in families. The two constructions are inverse. Indeed, any ambiguity
after pullback is a character of the covering group.
It is already detected by restriction to \(C\), since a
trivialization upstairs on \(F\) can be changed only by a
unit from the base, which the group fixes.

For the whole Picard group one must also test whether
restriction to \(E\) varies with the point of \(F\).
This explains the correspondence term on
\scanref{286}{scan~286}. Even with trivial group, the
Poincar\'e line on \(E_0\times E_0^\vee\) gives the identity
of \(E_0^\vee\), whereas an exterior product gives a constant
map. In the Igusa example an equivariant homomorphism
\(E_0\to F_0^\vee\) is killed by two, since translation
acts trivially on \(F_0^\vee\) and inversion acts on \(E_0\).
It vanishes since \([2]\) on \(E_0\) is surjective.

The group \(E_0^\vee[2]\) has length four and tangent
dimension one since \(d[2]=0\). Its identity component
is \(\mu_2\) for ordinary \(E_0\) and the whole kernel for
supersingular \(E_0\). This is the infinitesimal quotient in
the Igusa case of Fong, Maccan and Modin
\cite[Theorem~5.2 and proof of Proposition~5.13, pp.~26--27]{picard:FMM}. It contributes
exactly the extra tangent direction. Invariant forms on the
two curves descend through the \'etale cover because inversion
acts by \(-1=1\) on differentials. Hence both first Hodge
numbers are two, as the calculation on
\scanref{287}{scan~287} predicts. The product family
has its abelian subscheme \(C^\vee\). Does an arbitrary
deformation still have one?

\section{The fixed elliptic curve in a moving cover}

Allow any local Artinian \(W(k)\)-algebra \(R\) with residue
field \(k\). A marking identifies the special fibre with \(X_0\).
A point above the origin on the lifted cover is an auxiliary
choice. The next assertion is
\bookref{79}{Theorem~3.1, p.~51} of the book. Its proof is
due to GPT-6 Astra \cite[\S\S2--3]{ib:igusa23}.

\Needspace{12\baselineskip}
\begin{answer}
For every marked smooth proper deformation \(X/R\), its
double cover lifts and becomes, after choosing an origin,
an abelian scheme \(A\). The linear part \(\sigma\) of its
involution fixes pointwise a unique elliptic subgroup
\(F\) lifting \(F_0\). For \(E=A/F\), there are fppf exact
sequences
\begin{align*}
 0&\longrightarrow E^\vee[2]\longrightarrow
          (A^\vee)^\sigma\longrightarrow F^\vee\longrightarrow0,\\
 0&\longrightarrow\mu_2\longrightarrow\Pic^\tau_{X/R}
           \longrightarrow(A^\vee)^\sigma\longrightarrow0 .
\end{align*}
In particular the map to \(F^\vee\) is finite locally free
of rank eight and \(\Pic^\tau_{X/R}\) is flat over \(R\).
\end{answer}

\paragraph{Why the structure matters.}
Flatness already follows from the numerical criterion of
Ekedahl, Hyland and Shepherd-Barron \cite[Proposition~4.2,
pp.~31--32]{picard:EHSB}. Here \(h^2(\OO)=1\) by Serre
duality, since the two descended forms give a frame and
trivialize the canonical bundle. Also \(b_1=2\), by taking
invariants on the double cover with rational \(\ell\)-adic
coefficients for \(\ell\ne2\). Translation acts trivially
and inversion by \(-1\) on degree one. Thus
\(h^1(\OO)-h^2(\OO)=b_1/2\) on the only geometric fibre up
to extension. This criterion applies to the full Picard functor. Here \(\Pic^\tau\) is open, since on the
special fibre it is a union of components and the defining
condition is fibrewise.
The two sequences identify which finite groups
are present, also when the surface does not keep its product
description. We give the proof because the translation part
of the involution forces a splitting of a quotient
of the two-divisible group. Duality then gives the first
sequence. Descent of line bundles gives the second.

\begin{proof}
The marked finite \'etale cover and its involution lift uniquely
through a nilpotent thickening \cite[Tag 04DZ]{picard:Stacks}.
The cover is smooth and proper over \(R\). Lift the origin
by smoothness. Laurent and Schr\"oer
\cite[Proposition~4.3, pp.~13--14]{picard:LaurentSchroer}
give the unique abelian scheme structure with this origin.
If \(c=\tau(0)\), then \(\tau=t_c\sigma\), where
\(\sigma\) fixes zero and hence is a group automorphism
\cite[\S1, pp.~3--4]{picard:ACM}.
Evaluating the square at zero and then on all of \(A\) gives
\[
                  (1+\sigma)c=0,\qquad \sigma^2=1 .
\]
See \bookref{82}{Lemma~3.5, p.~54}. The first equality
will force a splitting.

\smallskip\noindent
\textit{Division on the \'etale quotient.}
We follow \bookref{83}{the proof of Proposition~3.7,
p.~55}. Write \(G=A[2^\infty]\). Use the Serre--Tate
equivalence and rigidity in Katz's account of Drinfeld's
proof \cite[Lemmas~1.1.1--3 and Theorem~1.2.1,
pp.~141--146]{picard:Katz}. A deformation of an abelian
variety here is equivalent to one of its two-divisible
group, with compatible morphisms. Reduction on homomorphisms
of two-divisible groups is injective. Indeed a map reducing
to zero has image killed by a fixed power of two, by the
finite filtration of the formal group by powers of the
maximal ideal, and its source is divisible. This argument
would fail on the single level \(G[2]\).

The \'etale quotient and its specified factors lift uniquely.
At each finite level the connected components of the special
fibre lift as open and closed subschemes by lifting
idempotents. Their labels form the constant component
group over this strictly henselian base. The maps to these
groups are faithfully flat since the pieces are finite
locally free of positive rank. The labels and maps commute
with the transition maps. Dualize the \'etale quotient
corresponding to \(F_0^\vee\) on \(G^\vee\). This gives
\(M\simeq\mu_{2^\infty}\) inside \(G\). Projecting onto the
\'etale factor corresponding to \(F_0\) gives
\[
 0\longrightarrow H\longrightarrow\bar G=G/M
       \xrightarrow{\pi} T=(\mathbf Q_2/\mathbf Z_2)_R
       \longrightarrow0 .
\]
Here \(M\) maps to zero on the constant group and \(H\)
lifts \(E_0[2^\infty]\). These quotients and kernels can be
taken level by level. At level \(2^n\) the quotient by
\(M[2^n]\) is the corresponding torsion of \(\bar G\)
by divisibility of \(M\). Projection onto \(T[2^n]\)
is surjective on the special fibre and faithfully flat
by the same component argument. The kernels are finite
locally free and multiplication by two between consecutive
kernels is surjective as a sheaf, by correcting a lift by
a point above \(T[2]\).

The special action preserves the two specified quotients,
so the lifted action does too. Rigidity gives \(-1\) on
\(H\) and \(1\) on \(T\). Thus on \(\bar G\)
\[
                 1+\sigma=\delta\pi,\qquad
                 \pi\delta=[2]_T .
\]
Since \([2]c\) reduces to zero, the formal group filtration
puts \(c\) in \(G(R)\). Its projection is the generator
of \(T[2]\), as one sees on the special fibre. Hence
\(\delta\) kills \(T[2]\) by the affine relation on \(c\).
Factor it through \([2]:T\to T\), writing
\(\delta=j[2]\). Cancellation of this epimorphism gives
\(\pi j=1\) and \(\sigma j=j\). The same cancellation on
the special fibre identifies \(j_k\) with the original
inclusion.

The preimage \(G_F\) of \(j(T)\) is an extension of \(T\)
by \(M\) with quotient \(G/G_F=H\). Indeed the splitting
identifies \(\bar G=H\oplus j(T)\). At every level take
the inverse image of the second factor. This is finite
locally free and divisible in the limit since both \(M\)
and \(T\) are. Rigidity gives the identity action on
\(G_F\). Serre--Tate gives maps \(F\to A\to E\) lifting
the inclusion and projection. Their composite vanishes
by rigidity. The first map is a closed immersion since it
is proper with finite fibres and its finite kernel has
zero augmentation ideal by Nakayama's lemma. The second
map is smooth surjective by the fibre criterion. Its kernel
is \(F\), since the map from \(F\) into the smooth kernel
is an isomorphism on the special fibre, hence an isomorphism
by flatness over \(R\) and Nakayama's lemma on the ideal.
The actions are \(1\) on \(F\) and \(-1\) on \(E\). For any other
fixed lift, its multiplicative subgroup has the same inclusion
as \(M\), after identifying their constant duals, by rigidity.
Modulo \(M\) its projection to \(T\) is an isomorphism
of \'etale groups by reduction. The inverse gives a section
of \(\pi\) reducing to \(j_k\). Rigidity identifies the
sections, then Serre--Tate identifies the elliptic subgroups.

\smallskip\noindent
\textit{Duality.}
For the exact dual sequence compare Achter and
Casalaina-Martin \cite[Lemma~1.3, pp.~6--7]{picard:ACM}.
Here the special fibre is split, so we can argue directly.
Restriction \(A^\vee\to F^\vee\) is smooth and surjective by
the fibre criterion. Its kernel is smooth, and the natural
map from \(E^\vee\) to this kernel reduces to an isomorphism.
It is therefore an isomorphism over \(R\) as well.
The map \(1-\sigma^\vee\) on \(A^\vee\) lands in
\(E^\vee\) and acts there by two. A local lift of a section
of \(F^\vee\) can be made fixed by subtracting a local
half of its image under this map. Such halves exist fppf
locally. The fixed lifts form a torsor under \(E^\vee[2]\),
finite locally free of rank four. See
\bookref{85}{Lemma~3.8, p.~57}.

\smallskip\noindent
\textit{Descent.}
Translations act trivially on \(A^\vee\). An invariant
class is represented fppf locally by a line \(L\) with
an isomorphism \(\alpha:\tau^*L\to L\). Its square
\(\alpha\,\tau^*\alpha\) is a unit on the base, since an
abelian scheme has universally only base functions.
Adjoin a square root of the inverse unit and rescale
\(\alpha\). This faithfully flat change gives the cocycle
identity and the line descends. Linearizations of the
trivial line are exactly the characters \(\mu_2\).
The norm as in \eqref{comp:product} shows that all these
descents belong to \(\Pic^\tau\), and every torsion
class modulo algebraic equivalence pulls back into
\(A^\vee\). This proves the second sequence, in the
spirit of Jensen's field argument
\cite[Theorem~2.1 and Remark~2.14]{picard:Jensen}.
The rescaling verifies the needed local surjectivity
in this relative situation.

The two maps are torsors under finite locally free groups
of ranks two and four. Finite locally free schemes descend
effectively in the fppf topology. Thus the composite is
represented by a finite locally free scheme of rank eight
over \(F^\vee\), which is smooth over \(R\).
See \bookref{85}{Lemma~3.9, p.~57} and the
\bookref{86}{conclusion on p.~58}, or the
\paperref{11}{proof of Theorem~1, p.~11} of the paper.
\end{proof}

\section{Two different obstructions}\label{comp:two}

The two diagrams on \scanref{294}{scan~294, folio~293}
concern a first-order family. In the first one the target
of the Albanese map is allowed to move. In the second one
a point of the Picard scheme is prescribed. We interpret
the superscript \(00\) in the sense of Grothendieck
\cite[Th\'eor\`eme~3.3 and Remarques~3.4, pp.~237--239]{picard:FGA}.
It asks for an abelian subscheme of the relative Picard scheme
giving the reduced neutral group of the special fibre. The
earlier reading \cite[E06--E07 and R04]{ib:57-pinch} also
records uncertainty about that superscript.
For the two diagrams see \bookref{97}{pp.~69--70} of the book,
and for their relation to the circled line see
\bookref{99}{pp.~71--72}. We shall compute both tests in the same frame.

\subsection{Which direction loses the fibration?}

Let \(q:X_0^{\rm cov}=E_0\times F_0\to X_0\) be the cover
and \(\varphi:F_0\to C_0\) the quotient. To read
\scanref{297}{scan~297, folio~296}, use \(A=F_0\),
\(A_1=C_0\), \(B=E_0\) there. Thus the translating factor
comes first in that diagram. By \eqref{comp:product} the
pullback on torsion components is
\[
 (m,n)\longmapsto(\varphi^\vee m,n)
 \quad\text{from }C_0^\vee\times E_0^\vee[2]
 \quad\text{to }F_0^\vee\times E_0^\vee[2].
\]
The isogeny \(\varphi\) is \'etale, so its differential
is invertible. The dual isogeny has kernel \(\mu_2\)
\cite[Corollary~1.3(ii)]{ib:oda69},
so \(d(\varphi^\vee)=0\).
The second factor has the whole tangent space of \(E_0^\vee\).
In particular \(q^*\) on \(H^1(\OO)\) kills exactly the
first summand. In the target we have written only the fixed group.
The map onto it is fppf surjective, so the final \(\mu_2\)
on the sheet cannot be a nonzero fppf cokernel of this map.
We leave the cancelled label and the indices at the foot of
the sheet undecided.

\paragraph{Jets on the fixed surface.}
For two copies of the same ordinary curve, Kass asks which
directions of the Picard scheme lift to every order and
which already fail to lift to order two
\cite[\S6, pp.~12--13]{comp:kass}. With the surface fixed,
an order \(m\) jet through the identity is a point over
\(k[z]/(z^{m+1})\) specializing to the identity.
In \eqref{comp:product} the first factor is smooth and the
second has identity component \(\mu_2\). Thus every direction
in the first factor lifts to a formal arc. If the second
coordinate is \(1+\lambda z\) to first order with
\(\lambda\ne0\), its square modulo \(z^3\) is
\(1+\lambda^2z^2\), for every choice of quadratic term.
This answers both questions. In Kass's spectral sequence
the edge map is pullback to the cover. Its kernel is
\(H^1(\langle\tau_0\rangle,k)\) by the five-term sequence,
so this kernel is precisely the liftable line, as suggested
there. The same proof works with unequal ordinary factors.
For a supersingular \(E_0\) the corresponding equation at zero
is \(s^4=0\), as we verify in \S\ref{comp:trace} below. Here
the first failure occurs at order four.

The square of a tangent vector gives another way to
read the order-two test. On an affine cover, lifting
the transitions \(1+zu_{ij}\) to
\(1+zu_{ij}+z^2b_{ij}\) requires and suffices that
\(b_{ij}+b_{jk}-b_{ik}=u_{ij}u_{jk}\) on ordered
triples. Thus the obstruction is \(u\cup u\).
For ordinary \(E_0\) it is nonzero off the liftable
line. In \cite[Proposition~1.2(ii), pp.~1--2,
file with suffix \texttt{v2}]{picard:Chai} the pairing
is perfect by Serre duality. Its passage to the
exterior square requires supersingular \(E_0\).
Section~\ref{comp:paired} uses only perfectness
and the vanishing on the line from \(C_0\).
For the calculation with both heights see
\bookref{105}{pp.~77--78} of the book.

\paragraph{Moving the surface.}

Write \(t_D=\Lie D\) and take a square-zero base \(k\oplus V\)
with \(V\) finite-dimensional. Write the Kodaira--Spencer map as
\(\mu:V^\vee\to H^1(X_0,T_{X_0})\). Compare
\[
\begin{aligned}
 u=H^1(da): H^1(X_0,T_{X_0})
     &\longrightarrow H^1(X_0,\OO_{X_0})\otimes t_{C_0},\\
 v=a^*: H^1(C_0,T_{C_0})
     &\longrightarrow H^1(X_0,\OO_{X_0})\otimes t_{C_0}.
\end{aligned}
\]
Grothendieck writes the source of the second map on the
dual side. Biduality identifies variation of the target
with variation of its dual. In particular the image is
\(a^*H^1(C_0,\OO_{C_0})\otimes t_{C_0}\).
The fibration lifts to some moving elliptic curve precisely
when \(\im(u\mu)\subseteq\im v\). Indeed, smooth affines
have trivial first-order deformations. The gluing maps for
source and target are identities plus derivations. If the
target has deformation class \(\nu\), the two gluings of
the local lifts of \(a\) differ by the cocycle for
\(u\mu-v\nu\). Local changes to the lifts add coboundaries.
Any \(\nu\) is realized by gluing, and a lift of the origin
makes the resulting proper smooth curve elliptic. Thus we
can solve for \(\nu\) exactly under the stated image condition.

The frame on the cover descends, so \(u\) is induced by
projection onto \(t_{F_0}\) followed by \(d\varphi\).
By the first factor of \eqref{comp:product}, \(v\) has image
\(t_{C_0^\vee}\otimes t_{C_0}\). Modulo it, \(u\) maps
the four-dimensional tangent space onto
\[
                     H^1(E_0,\OO_{E_0})\otimes t_{F_0}.
\]
This is the line circled on \scanref{297}{scan~297}. The fibration survives
on a three-dimensional hyperplane. This projection kills the
\(t_{E_0}\) direction of the frame, whereas the pullback on
\(H^1(\OO)\) kills the summand coming from \(C_0\).

\subsection{An elliptic subgroup inside the Picard scheme}

The first test has an exact counterpart over the Artinian bases
of the theorem.
We give the argument of
\bookref{101}{Theorem~3.18, p.~73}, with
\bookref{102}{conclusion on p.~74}. Claude Opus~5.6 gave the
first proof and Claude Fable~5.2 gave the proof printed there
\cite[Theorem~18 and authorship, pp.~19--21 and 30]{ib:igusa23}.
With \(\rho:A\to E=A/F\), factor
\(1-\sigma=b\rho\). Then \(\rho b=[2]\) and
\[
           h=-b|_{E[2]}:E[2]\longrightarrow F[2]
\]
vanishes on the special fibre, since \(b_k(e)=(2e,0)\).
The map \((e,f)\mapsto b(e)+f\)
onto \(A\) has kernel the graph of \(h\). Indeed lift the
image in \(E\) through multiplication by two, then correct
by a point of \(F\). This is
\bookref{86}{Proposition~3.10, p.~58},
\bookref{87}{proved on p.~59}.

Since \(\rho\) is an epimorphism, applying \(\sigma\)
to \(b\rho=1-\sigma\) gives \(\sigma b=-b\).
If \(h=0\), the map \((e,f)\mapsto(2e,f)\) identifies
the graph quotient with \(E\times F\), in the original
marking on the special fibre. Its linear action is \((-1,1)\). Now \(c=(c_E,c_F)\) satisfies
\(2c_F=0\) and \(c_F\) lifts \(P\). Thus the projection to
\(F/\langle c_F\rangle\) descends and lifts \(a\). Any such
lift of \(a\) gives by pullback a homomorphism from an abelian
scheme to \(\Pic^\tau\) lifting the inclusion of \(C_0^\vee\).
It is a closed immersion. Indeed it is proper since the source
is proper and the target separated, and quasi-finite by its
special fibre, hence finite. The cokernel on structure sheaves
vanishes on reduction and so is zero by Nakayama's lemma.

Conversely, suppose an abelian subscheme has special fibre
the reduced neutral Picard variety. The first factor in
\eqref{comp:product} identifies this fibre with \(C_0^\vee\)
by \(a^*\). Pull the inclusion back along the cover into
\(A^\vee\) and dualize. This gives \(g:A\to C'\) for an elliptic curve
\(C'\) lifting \(C_0\), with \(g_k(e,f)=\varphi(f)\).
The two maps \(g\sigma,g\) agree on the special fibre, so
rigidity gives \(g\sigma=g\). Thus \(gb\rho=0\), and \(gb=0\)
by faithful flatness of \(\rho\). The restriction
\(g|_F\) is finite \'etale, by the fibre criterion applied
to the lift of \(\varphi\) and properness. The map \(h\)
therefore takes values in the finite \'etale kernel of
\(g|_F\). Formal unramifiedness gives \(h=0\) from \(h_k=0\),
even though \(E[2]\) need not be reduced. This proves that the
fibration and the abelian subscheme exist on exactly the
same deformations.

For the equation, the map to the \'etale quotient of \(F[2]\)
induced by \(h\) also vanishes by reduction. The choice of an
\'etale Tate basis of \(F_0^\vee\) identifies \(F[2]^0\)
with \(\mu_2\) by duality. Hence \(h\) is a character of
\(E[2]\), that is, a point \(Q\) of \(E^\vee[2]\) reducing to
zero. Here we use the perfect pairing of the two kernels of
multiplication by two on dual abelian schemes
\cite[Corollary~1.3(ii), pp.~69--70]{ib:oda69}.
It comes from the descent characters for this isogeny.
We identify an elliptic curve with its dual by the canonical
principal polarization. In the
\bookref{80}{miniversal hulls of Theorem~3.2, p.~52},
\(s\) is the formal coordinate of \(Q\). Thus the equation
in both cases is \(s=0\).
The hulls describe the marked unpointed problem up to
miniversality. No choice of an origin is included in that problem.
Indeed changing the lifted origin by \(d\) transports the group
law by translation. In the resulting coordinates the affine
constant changes by \((\sigma-1)d\), leaving the linear action
and the construction of \(h\) unchanged.

\paragraph{A direction outside the hyperplane.}
Here is the concrete deformation of GPT-6 Astra
\cite[Proposition~14 and proof of Theorem~3, pp.~15--16]{ib:igusa23}.
Over \(k=\overline{\mathbf F}_2\) take two labelled copies of
\(y^2+xy=x^3+1\), with \(P=(0,1)\) on the translating
factor. Use the ring \(R=k[\epsilon]/(\epsilon^2)\).
The curve is ordinary, since inversion fixes the nonzero point
\(P\). In ordinary Serre--Tate coordinates take
\[
             q_A=\begin{pmatrix}1&1+\epsilon\\1&1\end{pmatrix}.
\]
Rows index the \'etale Tate basis of the variety and columns
that of its dual, in the order \(E_0,F_0\).
Katz \cite[Theorem~2.1, pp.~148--158]{picard:Katz} gives
existence, duality by transposition, and the criterion that
\(f:D_0\to D'_0\) lift between such deformations,
\[
                 q_D(x,f^\vee y)=q_{D'}(fx,y).
\]
The signs for the involution agree because both off-diagonal
entries square to one. The second row lifts the constant
\(F_0\) as a fixed subgroup. Translation by its point \(P\)
gives the required affine involution, free since it is free
after reduction. This quotient exists as a scheme by
\cite[Tag 07S7]{picard:Stacks}, since the cover is projective
over the Artin ring (an ample line on its special fibre
extends after taking a high power of two by the unit sequence).
See \bookref{90}{Proposition~3.14,
pp.~62--63} and \bookref{91}{the proof of Theorem~3.3, p.~63}.

A lifted abelian subscheme would give a map to \(A^\vee\)
lifting \(f=(0,\varphi^\vee):C_0^\vee\to A_0^\vee\).
Choose \(x\) mapping to the second basis vector, possible
since \(\ker\varphi^\vee=\mu_2\) and the isogeny induces an
isomorphism on \'etale Tate modules. With \(y\) the first
basis vector of \(A_0\), \(f^\vee y=0\), whereas
\(q_{A^\vee}(fx,y)=1+\epsilon\). This excludes every
deformation of the proposed source. The rank-eight map
persists.

\subsection{A line bundle which does not lift}

The lower diagram of \scanref{294}{scan~294} concerns a single line \(L\).
The triple-overlap obstruction used by Grothendieck
\cite[Lemme~2.6]{picard:FGA} has the following form, as
in Ogus \cite[Corollary~1.14, p.~12]{ib:ogus79} and the
calculation \cite[P23]{ib:proof-pic-lef}. If gluing of the
surface uses \(1+D_{ij}\), lift the transition functions of
\(L\) by the same functions in the local trivializations.
From \(g_{ij}g_{jk}=g_{ik}\), the defect is
\[
 \frac{g_{ij}(1+D_{ij})(g_{jk})}{g_{ik}}-1
               =\frac{D_{ij}(g_{jk})}{g_{jk}} .
\]
Changing lifts adds a coboundary. This contraction with
\(d\log L\) gives a class in \(V\otimes H^2(X_0,\OO_{X_0})\).
Its vanishing means precisely that \(L\) lifts. It vanishes
on the neutral component since its group of \(k\)-points is
divisible by two and the obstruction group is killed by two.

Keep \(F_0\) constant and replace the first curve by
\[
                    E_\epsilon:\quad y^2+xy=x^3+1+\epsilon .
\]
Now the fibration and the abelian subscheme both lift,
by \eqref{comp:product}. But the special Picard point with
coordinates \(0,(0,1)\), using the principal polarization,
cannot lift. Here a section of the surface exists by smoothness
over the Artin ring. Rigidifying along it identifies relative
Picard points with line bundles modulo pullback from the base,
by descent and uniqueness of rigidified isomorphisms. Indeed
the fibres are geometrically integral, and base functions give
all functions universally. On this curve inversion sends \(y\) to \(y+x\), so
the nonidentity component of the two-torsion is given by
\(x=0\), \((y-1)^2=\epsilon\). It is free of rank two
over \(R\) with basis \(1,y-1\), but every square in \(R\)
lies in \(k\). Hence there is no section through that point.
The line lifts after adjoining a square root of \(\epsilon\),
a finite faithfully flat extension. This is the distinction
between a lift after flat extension in the proof of
\cite[Proposition~4.2]{picard:EHSB} and a lift over the
given ring. See \bookref{94}{Example~3.17, p.~66}.

Conversely, does lifting all the points imply flatness?
On \bookref{98}{p.~70} of the book this is tested on
the fourfold of GPT-6 Astra in
\bookref{672}{Theorem~12.60, p.~644}. After the base change
\(t\mapsto\epsilon\) to \(R=k[\epsilon]/(\epsilon^2)\),
its \(\Pic^\tau\) is the product of an abelian scheme,
the two-torsion of an elliptic curve with supersingular
special fibre, and \(\Spec R[z]/(z^4,\epsilon z^2)\).
The last two factors have just one geometric point
each on the special fibre. Thus \(\Pic^\tau=\Pic^0\),
and smoothness on the first factor and the two zero
sections lift every geometric point over the corresponding
dual numbers. Yet \(z^2\) is killed by \(\epsilon\) and
survives modulo \(\epsilon\). In a flat module over \(R\)
the kernel of multiplication by \(\epsilon\) would equal
its image. So the last factor is nonflat, and the same
holds for the product by faithfully flat projection.

\paragraph{What the comparison with Mumford establishes.}
Grothendieck reports an infinitesimal variation in
\cite[Remarque~2.9, p.~235]{picard:FGA}. His
letter of 31 March 1962 \cite[pp.~27--28]{picard:Letters}
mentions the example. The particular universal first-order
family on p.~27 is supplied by the editorial note. For
ordinary \(E_0\), Chai's calculation \cite[Theorem~2.4,
pp.~6--7]{ib:chai-first,picard:Chai} gives tangent dimensions six and
five on the two components over the universal first-order
base. Indeed the vertical dimension is two, and the image
on the four-dimensional base is the kernel of the obstruction
just computed. On the neutral component that obstruction
vanishes. On the other one the functional is the same at
every closed point, since two such points differ by a neutral
class. Its target is one-dimensional and it is nonzero. For
the displayed curve it suffices to restrict to \(E_\epsilon\).
For any ordinary \(E_0\) take the Serre--Tate parameter of
the first curve to be \(1+\epsilon\). Its nonidentity
two-torsion component has no section. Indeed, the canonical
double of a lift of the nonzero point is the image of
the Tate generator under the homomorphism in
\cite[proof of Theorem~2.1, pp.~150--152]{picard:Katz}.
In the formal multiplicative coordinate this is \(1+\epsilon\),
whereas a point of order two would have double \(1\).
Here one doubling kills the formal kernel since
\(\epsilon^2=2=0\). Use the principal polarization and
\eqref{comp:product} as before.
The lost dimension means that the point does not lift over
the whole base. Both
components are open and closed over this Artin base, hence
flat by the theorem. The nonidentity component is faithfully
flat and is a torsor under the neutral one, since the
difference of any two of its sections lies in the neutral
component, as can be tested on geometric fibres. Translation between
them need exist only after faithfully flat base change.
In particular the nonidentity component cannot factor through
a proper closed subscheme of the base. A base function vanishing on a faithfully flat cover
is zero. This distinguishes the
obstruction calculation in Chai's Theorem~2.4(i)--(ii)
from the inference in (iii) and the factorization proposed
in Remark~(1) \cite[p.~7, file with suffix \texttt{v2}]{picard:Chai}.
The proof on p.~7 concerns the universal first-order
deformation over \(S_1=\Spec R_1\). Part (iii) on p.~6
prints \(S\), which in \S2.3 also varies the Picard point.
If \(R_0\) is the local ring of that point on the special
Picard scheme modulo the square of its maximal ideal, the
simultaneous first-order base has ring \(R_0\times_k R_1\).
Indeed the tensor product retains the mixed term
\(I_0\otimes_k I_1\) of the two maximal ideals \(I_i\).
This term vanishes in the fibre product.
Compare \bookref{95}{\S3.8.2, pp.~67--68} and
\paperref{28}{\S9.1, pp.~28--29} of the separate paper.
This resolves the proposed reconstruction for these marked
surfaces. The actual details of Mumford's example remain
undetermined by those reports.

\subsection{The two tests in the same tangent space}\label{comp:paired}

Assume both curves ordinary, and let \(L\) represent a
\(k\)-point of the nonidentity component of \(\Pic^\tau\).
The calculation of Chai \cite[Corollary~2.2 and
Theorem~2.4(i)--(ii)]{ib:chai-first} singles out a nonzero
Hodge class. We locate it relative to the fibration, using
the two maps of \scanref{294}{scan~294}. Put
\[
 U_C=a^*H^1(C_0,\OO_{C_0}),\qquad U_E=H^1(E_0,\OO_{E_0}).
\]
View \(U_E\) as the tangent line to the second factor
of \eqref{comp:product}. Write \(e,f\) for the invariant
vector fields obtained from bases on \(E_0,F_0\).
A first-order deformation over the dual numbers has class
\[
       D=(x_C+x_E)e+(y_C+y_E)f,\qquad
       x_i,y_i\in U_i,\quad i=C,E .
\]

\begin{comparison}
The Albanese fibration lifts to a moving elliptic curve
if and only if \(y_E=0\). The line bundle \(L\) lifts
if and only if \(x_E=0\). In particular the simultaneous
lifting locus has dimension two in the four-dimensional
tangent space.
\end{comparison}

\begin{proof}
The first assertion is the projection computed above.
For the second, let \(\omega_e,\omega_f\) be the dual
frame. The Hodge class \([d\log L]\) pulls back to zero
on the cover. Indeed the pulled-back line is algebraically
trivial and is therefore a square, since multiplication
by two on the dual abelian variety is surjective on
\(k\)-points. The frame pulls back to a frame. Thus
\[
        [d\log L]=\alpha\omega_e+\beta\omega_f,
        \qquad \alpha,\beta\in \ker q^*=U_C .
\]
Restrict to the section of \(a\). There \(L\) has degree
zero and is again a square. The form \(\omega_e\) restricts
to zero and \(\omega_f\) restricts to a basis, as one sees
after pulling the forms back along the \'etale cover
\(F_0\to C_0\). Restriction in degree one is inverse to
\(a^*\) on \(U_C\). Hence \(\beta=0\).
The ordinary deformation with parameter \(1+\epsilon\)
above shows \(\alpha\ne0\) for every such \(L\).

The obstruction is now \((x_C+x_E)\cup\alpha\).
The term \(x_C\cup\alpha\) comes from a curve and is zero.
Cup product on \(H^1(X_0,\OO_{X_0})\) is perfect by
Serre duality using the descended volume form.
Consequently the annihilator of \(\alpha\) is exactly
\(U_C\), which proves the assertion.
\end{proof}

Choose \(0\ne\eta\in U_E\). Each row below is realized
by gluing with a cocycle representing \(D\). Adding a
class in \(U_Ce+U_Cf\) changes neither answer.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
\(D\) & \(a\) lifts & \(L\) lifts & \(\Pic^\tau\) is flat\\
\midrule
\(0\)            & yes & yes & yes\\
\(\eta e\)       & yes & no  & yes\\
\(\eta f\)       & no  & yes & yes\\
\(\eta(e+f)\)    & no  & no  & yes\\
\bottomrule
\end{tabular}
\end{center}
For \(k\oplus V\) apply each projection to the whole
image of \(\mu\). This table concerns a prescribed point
on a moving surface. The jet question of Kass keeps the
surface fixed and prescribes an infinitesimal motion of
the point instead.

\section{What the trace remembers}\label{comp:trace}

The direction identified from \scanref{297}{scan~297} can be seen directly in the
trace calculation of Partsch \cite[Proposition~6.6, pp.~102--103,
and Theorem~6.7, p.~104]{picard:Partsch}. We use the numbering
of the journal. The torsor theorem used in
\bookref{102}{Remark~3.19, pp.~74--75} is Partsch's Theorem~4.4,
numbered 4.3 in the preprint. We consider his case \(p=d=2\) with a
section on the special fibre. Two points in the argument involve
the distinction between the cover as a variety and the cover as
a group.

\subsection{Which translation fixes the origin?}

On p.~102 Partsch denotes the deck transformation by \(\sigma\).
For us this is \(\tau\). With \(c=\tau(0)\), the two composites
appearing there are
\[
 t_{-c}\tau=\sigma,\qquad
 \tau t_{-c}=t_{c-\sigma(c)}\sigma=t_{2c}\sigma .
\]
Thus the second fixes zero precisely if \(2c=0\). The condition
\(\tau^2=1\) only supplies \(c+\sigma(c)=0\), as in
\bookref{82}{Lemma~3.5, p.~54}.

For example, over \(k[z]/(z^3)\) take constant ordinary curves
and \(\sigma=(-1,1)\). Choose \(c=(D,P)\), where \(D\) corresponds
to \(1+z\) in
\(\mu_4\simeq E[4]^0\). Such an identification comes by
dualizing the constant \'etale quotient of \(E^\vee[4]\).
Then \(2D\) corresponds to \(1+z^2\ne1\). Translation by \(P\)
still makes the action free, and the fibration to \(C_0\)
extends by the second projection. No change of the lifted
origin removes the distinction. A change by \(d\) reducing
to zero replaces \(c\) by \(c+(\sigma-1)d\). This changes
its double by \((-4d_E,0)=0\), since in characteristic two
doubling on the formal group has no linear term and \(z^3=0\).
Use \(t_{-c}\tau\) throughout for the group automorphism, as in \bookref{100}{\S3.8.3, p.~72}.

\subsection{Which trace is divisible by two?}

The morphism \(1+\sigma:A\to F\) exists for every deformation.
Indeed it is zero after projection to \(E\). It is invariant
under \(\tau\) by \(c+\sigma(c)=0\), so descends to \(X\).
On the special fibre it sends the orbit of \((e,f)\) to \(2f\).
It therefore gives \(a\) followed by the isogeny \(C_0\to F_0\)
with kernel \(F_0[2]/\langle P\rangle\simeq\mu_2\). This is
the inseparable factor in \bookref{100}{\S3.8.3, p.~72}
and \paperref{29}{\S9.2, pp.~29--30}.

To lift the projection itself by division one needs the trace
to vanish on \(A[2]\), as Partsch observes on p.~103.
With \(b,\rho,h\) as above we have
\[
 (1+\sigma)|_{A[2]}=([2]-b\rho)|_{A[2]}=h\rho|_{A[2]} .
\]
Here \(A[2]\to E[2]\) is fppf surjective. A lift to \(A\)
can be corrected by a half in \(F\) of its double.
Thus the trace vanishes there precisely when \(Q=0\).
This gives the exact scope of the extension in Proposition~6.6
and Theorem~6.7 for these surfaces. When \(Q=0\) the trace
factors uniquely through \([2]_A\), the fppf quotient by
\(A[2]\). In the product coordinates the resulting map
is projection to \(F\). On \(X\) one must still divide
the target by the translation \(\langle c_F\rangle\).
Conversely, any lift of \(a\), even to a varying target,
forces \(Q=0\) by \S\ref{comp:two}.

The passage from the connected and \'etale pieces to all
of \(A[2]\) on p.~103 needs this extra test.
Testing the induced maps on the successive subquotients of
a filtration of \(A[2]\) misses maps from one layer into
another. Over the dual numbers, for instance,
\[
       (\mathbf Z/2)_R\longrightarrow\mu_{2,R},
                  \qquad 1\longmapsto 1+\epsilon
\]
is nonzero but reduces to zero
\bookref{93}{(Example~3.15, p.~65)}. In the ordinary example outside the hyperplane, \(h\) factors
through the \'etale quotient of \(E[2]\). Indeed its restriction to
\(E[2]^0\simeq\mu_2\) is zero by Cartier duality and rigidity
of finite \'etale groups. This realizes the missing map in the
trace itself. When \(h=0\) the product description gives the
lift, even in the preceding example with \(2c\ne0\).

\subsection{Where the obstruction lies}

The count of Claude Opus~5.6, with the proof of Claude Fable~5.2
in \bookref{102}{Remark~3.19, pp.~74--75}, starts from Partsch's
parameters \cite[\S6.1.2 and Proposition~6.2, pp.~99--100]{picard:Partsch}.
Here the target curve moves.
To see what is being counted, first retain a section.
Lift \(F_0\to C_0\) as a marked \'etale cover of that target
and lift the origin. The cover is then an isogeny, with deck
translation by a point lifting \(P\). The Jacobian pulled
back along it has split three-torsion by nilpotent invariance.
Following Partsch \cite[Propositions~3.1--3.2 and
Corollary~3.3, pp.~82--84]{picard:Partsch}, choose a level
three basis lifting a constant one. The map to the affine
fine moduli scheme factors through \(\Spec R\), since the
covering elliptic curve has only base functions.
Thus the pullback is constant along the covering curve.
The descent automorphism fixing the section is inversion,
by rigidity from the special fibre. Conversely these data
give the quotient with section of \S1. They are recovered
by lifting the marked cover and restricting the pulled-back
Jacobian to the origin. Changing the lifted origin identifies
the two descriptions by translation.

With \(W=W(k)\), the ring for the ordinary translating curve
with its lifted point is
\[
        W[[q-1]][y]/(y^2-q)\simeq W[[u]],
          \qquad u=y-1,\qquad q-1=2u+u^2 .
\]
In Serre--Tate coordinates the fibre of \(F[2]\) above
the nonzero \'etale point is the torsor of square roots of
\(q\). To see this with the normalization of Katz
\cite[proof of Theorem~2.1, pp.~150--152]{picard:Katz},
choose a compatible Tate generator \((P_n)\) with \(P_1=P\).
Take \(n\) large enough for \(2^n\) to kill the formal
kernel on \(R\)-points. For any lift \(\widetilde P_n\)
put \(B=2^{n-1}\widetilde P_n\). It lifts \(P\) and its
double is \(q\) in the formal multiplicative coordinate.
Subtracting a half of \(2B\) in the formal group amounts
to choosing \(y^2=q\). The roots form a \(\mu_2\)-torsor
and the construction identifies it equivariantly with
the specified component of \(F[2]\), first on Artin tests
and hence on the finite schemes.
For the ring isomorphism, \(y-1\) belongs to the maximal ideal of the finite
local algebra on the left, so substitution defines the inverse
on power series. The map to the \(q\)-disc has zero differential
on the special fibre at this point. Its source is formally smooth
over \(W\). Including the other elliptic curve gives two
parameters for the Jacobian fibration. Dropping the section
adds one by Partsch's Theorem~4.4, pp.~89--90
(Theorem~4.3 of the preprint) and Proposition~6.1, pp.~95--96.
Indeed the relative Lie line on \(C_0\) is trivial since inversion
acts as \(1\) on tangent vectors, and \(h^1(C_0,\OO)=1\).
For a small extension the obstruction to lifting the torsor
lies in \(H^2\) of this Lie line tensored with the small
ideal, hence vanishes on the curve. For the constant
first-order Jacobian every section lifts, so the kernel
on tangent spaces is the whole \(H^1\) of the line.
The three parameters agree with the hyperplane found on
\scanref{297}{scan~297}. In the count on p.~100 after Partsch's
Proposition~6.2 the difference of the absolute and Jacobian
tangent dimensions here is \(4-2=2\). The torsor contributes
one of those two dimensions.

Zock \cite[Propositions~3.1--3.3 and Corollaries~3.4--3.5,
pp.~5--6]{picard:Zock} considers equal ordinary factors,
with the translating factor first. His conclusion that the
surface has obstructed deformations holds. The preceding
calculation distinguishes the two steps needed for that conclusion.
In his Proposition~3.1 the image of the forgetful map on tangent
spaces is the hyperplane just computed. For Proposition~3.3 and
Corollary~3.4, the map to the \(q\)-disc is ramified but both
the marked pair and the Jacobian deform smoothly over \(W\).
To prove Corollary~3.5 one must allow deformations that lose
the fibration and keep the independent coordinate \(s\) of \(Q\). We explain this directly
from the equations of GPT-6 Astra in
\bookref{87}{Lemma~3.11, pp.~59--60} and
\bookref{88}{Proposition~3.12, pp.~60--61}.
For their use by Claude Opus~5.6 and Claude Fable~5.2 see
\bookref{106}{Theorem~3.22, p.~78} and
\paperref{23}{Theorem~22, p.~23}.

In the ordinary case \(1+s\) belongs to \(\mu_2\), so
\(s^2+2s=0\). A nonzero \(s=\lambda\epsilon\) over the
dual numbers cannot lift modulo \(\epsilon^3\) in characteristic
two. Every lift has square \(\lambda^2\epsilon^2\).
A lift of the surface would give a lift of the point, since
we could lift the chosen origin on the cover by smoothness
and recover \(Q\) from the graph.

There is a useful difference for a supersingular first curve.
Use \(y^2+txy+y=x^3\) and \(s=X/Y,\ w=Z/Y\) in projective
coordinates at the origin. Choose a marking in which the special fibre is
\(y^2+y=x^3\), the supersingular curve over \(k\).
This gives a marked deformation chart by the Weierstrass
description \cite[Tags 072S and 072T]{picard:Stacks}.
Indeed the changes \(x=\lambda^2x'+r,\ y=\lambda^3y'+b x'+d\)
normalize \(a_2,a_3,a_4,a_6\) to \(0,1,0,0\). At the special
equation the linear changes of these coefficients are
\(3r,-3(\lambda-1)+2d,-b,-d\), so the linear system is
invertible. Now \(w(1+ts+w)=s^3\), and inversion fixes the
point exactly when \(s(2+ts+w)=0\). Indeed inversion
sends \((s,w)\) to \((-s,-w)/(1+ts+w)\) and \(w\) is
divisible by \(s\). Multiplying by the unit \(w-1\) gives
\[
                        s^4-ts^2-2s=0 .
\]
For \(t=0,\ s=z\) this holds over \(k[z]/(z^4)\). To realize
the surface, keep \(F\) constant, take the graph for this
point \(Q\) and use the image of \((0,P)\) for \(c\).
Here are the details of this use of
\cite[Proposition~10, pp.~11--12]{ib:igusa23}.
The graph in \(E\times F\) is finite locally free.
Its translation quotient is a scheme by
\cite[Tag 07S7]{picard:Stacks}. It is a proper smooth group
with connected fibres, by the quotient group law,
faithfully flat descent of flatness, properness of the product
and the special fibre calculation
\((e,f)\mapsto(2e,f)\). Thus it is an abelian scheme.
Inversion on the first factor preserves the graph. The copy
of \(F\) embeds, and projection to \(E\) by \((e,f)\mapsto 2e\)
has this copy as kernel. Indeed an element with \(2e=0\)
can be represented by \((0,f-h(e))\). The linear involution
fixes this \(F\) and its difference from the identity,
taken as \(1-\sigma\), sends \([e,f]\) to \([2e,0]\).
Consequently \(b(e)=[e,0]\), and restriction to \(E[2]\)
recovers the specified \(h\) with the required sign.
Composing with translation by \([0,P]\) gives an affine
involution, free by reduction. The quotient is a smooth proper scheme by the same
projectivity and descent argument as for the ordinary example.
The surface cannot lift over \(k[z]/(z^5)\). Indeed lift the origin as before and
use the marked chart to recover compatible coefficients.
Every lift has \(s=z\bmod z^4,\ t=0\bmod z^4\), giving
\(s^4-ts^2=z^4\ne0\). In this family the parameter
survives through degree three and meets its first obstruction
in degree four. In the ordinary example it stops in degree two.

\clearpage
\hypertarget{ib.pages}{}
\section*{Where to find the arguments in the book}
The printed page in the first column links to the passage in
\href{https://hexagonmath.org/2612.01820v8}{Tome~I.B, v8} \cite{comp:book}.
The second column gives its position in the 819-page PDF. The last column
links to the corresponding pages of the
\href{https://hexagonmath.org/2612.01820v7}{106-page v7}.
The distinction matters most for the two obstruction maps. The discussion
of scans \scanref{294}{294} and \scanref{297}{297} now stands between the count of tangent dimensions
and the trace calculation.

\begin{center}
\small
\renewcommand\arraystretch{1.16}
\begin{tabular}{rrll}
\toprule
Page & PDF & Passage in the 819-page edition & v7 page\\
\midrule
\place{79}{51} & 79 & Theorem 3.1, the rank-eight morphism & \earlier{59}{50}\\
\place{80}{52} & 80 & Theorem 3.2, the two hulls & \earlier{60}{51}\\
\place{82}{54} & 82 & Lemma 3.5, the affine involution & \earlier{62}{53}\\
\place{83}{55} & 83 & Proposition 3.7, splitting on division points & \earlier{63}{54}\\
\place{85}{57} & 85 & Lemmas 3.8--9, fixed points and descent & \earlier{65}{56}\\
\place{86}{58} & 86 & End of the rank argument and Proposition 3.10 & \earlier{66}{57}\\
\place{87}{59} & 87 & Graph of the gluing map and Lemma 3.11 & \earlier{67}{58}\\
\place{88}{60} & 88 & Proposition 3.12, affine parameters & \earlier{68}{59}\\
\place{90}{62} & 90 & Proposition 3.14, the off-diagonal example & \earlier{70}{61}\\
\place{91}{63} & 91 & Proof of Theorem 3.3 & \earlier{71}{62}\\
\place{93}{65} & 93 & Example 3.15, failure of rigidity & \earlier{73}{64}\\
\place{94}{66} & 94 & Example 3.17, the two-torsion point & \earlier{74}{65}\\
\place{95}{67} & 95 & \S3.8.2, tangent dimensions & \earlier{75}{66}\\
\place{97}{69} & 97 & \scanref{294}{Scan 294}, moving the target and the cup product & ---\\
\place{98}{70} & 98 & Lifting points and flatness & ---\\
\place{99}{71} & 99 & \scanref{297}{Scan 297}, the cokernel and the missing direction & ---\\
\place{100}{72} & 100 & \S3.8.3, the trace and the choice of origin & \earlier{76}{67}\,\({}^{*}\)\\
\place{101}{73} & 101 & Theorem 3.18, the Albanese criterion & \earlier{77}{68}\\
\place{102}{74} & 102 & End of the proof and Remark 3.19 & \earlier{78}{69}--\earlier{79}{70}\\
\place{105}{77} & 105 & Cup squares and the first obstructed jet & ---\\
\place{106}{78} & 106 & Theorem 3.22, obstructed deformations & \earlier{81}{72}\\
\place{665}{637} & 665 & Example 12.56, the product formula & ---\\
\place{672}{644} & 672 & Theorem 12.60, the fourfold & ---\\
\bottomrule
\end{tabular}
\end{center}
\smallskip\noindent
\({}^{*}\) The earlier text gives the inseparable factor. For the two orders
of composing translation with the deck involution see p.~72 of the 819-page edition.
The dashes mark passages without a counterpart at that location in v7.

\clearpage
\bibliographystyle{plainnat}
\bibliography{companion}
\end{document}